\documentclass[11pt,a4paper,reqno,oneside]{amsart}
\usepackage[left=24mm,right=24mm,top=23mm,bottom=23mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\usepackage{orcidlink}
\hypersetup{pdftitle={Sharp asymptotics for the rank deficiency of Bernoulli random matrices}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\spn}{span}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F_2}
\newcommand{\Z}{\mathbb Z}

\newcommand{\sg}{\{-1,1\}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\tr}{\mathsf T}
\newcommand{\question}[1]{\par\medskip\noindent\emph{#1}\enspace}
\newcommand{\topic}[1]{\par\medskip\noindent\emph{#1.}\enspace}
\newcommand{\op}{\mathrm{op}}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\AtBeginDocument{\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}%
  \setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}%
  \setlength{\abovedisplayshortskip}{2pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{4pt plus 2pt minus 2pt}}
\title[Rank deficiency of Bernoulli random matrices]{Sharp asymptotics for the rank deficiency of Bernoulli random matrices}
\author{Huaijin Liang}
\address{Institute for Financial Studies, Shandong University,
Jinan 250100, China}
\email{lianghuaij@gmail.com}
\author{Kexin Yu}
\address{School of Mathematics, Shandong University,
Jinan 250100, China}
\email{kexinyu01@gmail.com}
\author[Tingzhou Yu]{Tingzhou Yu\,\orcidlink{0009-0005-0414-7522}}
\address{Department of Mathematical and Statistical Sciences,
University of Alberta, Edmonton, AB T6G 2R3, Canada}
\email{tingzho1@ualberta.ca}
\begin{document}
\begin{abstract}
Let $B$ be an $n\times n$ random matrix with independent Bernoulli$(1/2)$
entries. We prove that there is an absolute constant $c>0$ such that
\[
 \mathbb P[\operatorname{rank}(B)\le n-k]
 =\kappa_{n,k}\,S(n+1,n-k+1)\,2^{-nk}\big(1+O(e^{-c\sqrt n})\big),
 \qquad \forall\,1\le k\le n.
\]
Here $\kappa_{n,k}=2$ for $k\le n-2$ and $\kappa_{n,k}=1$ for
$k\in\{n-1,n\}$, and $S(m,\ell)$ is the number of partitions of the set $\{1,\ldots,m\}$ into $\ell$
nonempty subsets. For fixed
$k$ this asymptotic bound was conjectured by Jain, Sah and Sawhney. Our result is
stronger than the bound
$\mathbb P[\operatorname{rank}(B)\le n-k]=(1/2+o(1))^{nk}$, which was
conjectured for all $k$ by Hunter, Kwan, Sauermann and Sawhney.
\end{abstract}
\maketitle

\section{Introduction}

Let $B$ be an $n\times n$ random matrix with independent Bernoulli$(1/2)$
entries. For $k=1$,
Tikhomirov~\cite{Tik} proved that
\[
 \Prob[\rank(B)\le n-1]=(1/2+o(1))^n .
\]
Tran and Vu~\cite[Section~5]{LV} suggested that for every fixed $k$
\begin{equation}\label{rate}
 \Prob[\rank(B)\le n-k]=(1/2+o(1))^{nk}
\end{equation}
(see also~\cite[Section~4]{Vu}). This was proved by Jain, Sah and
Sawhney~\cite[Theorem~1.1]{JSS}. Hunter, Kwan, Sauermann and
Sawhney~\cite{HKSS} conjectured that~\eqref{rate} holds for all $k$, and
Song and Wang~\cite[Theorem~1.1]{SW} proved it for $k=o(\sqrt{\log n})$ (see~\cite{LV,Vu,HKSS} for i.i.d.\ Rademacher entries).

The estimate~\eqref{rate} determines the probability only up to a factor
$2^{o(nk)}$. Jain, Sah and Sawhney also stated a stronger conjecture for
fixed $k$, which concerns the probability itself (see the paragraph after
Conjecture~1.3 in~\cite{JSS}). It says that, up to a factor $1+o(1)$, the
probability that $\rank(B)\le n-k$ is the probability that $B$ has at most
$n-k$ distinct nonzero rows or at most $n-k$ distinct nonzero columns.
Thus low rank should typically be explained by repeated and zero rows
alone, or by repeated and zero columns alone.

For $k=1$ and i.i.d.\ Rademacher random matrices, this is an older conjecture (see~\cite[Conjecture~1.1]{TV}). For $k=1$ the statement was proved by Litvak
and Tikhomirov~\cite{LT} for sparse Bernoulli random matrices, by Jain, Sah and
Sawhney~\cite{JSSa} for fixed distributions with finite support which are
not uniform on their support, and by Hu, Song and Wu~\cite{HSW} for uniform
distributions on finite sets. For fixed $k\ge2$ it was
proved by Huang~\cite{Hua} for sparse Bernoulli random matrices, where zero rows
and zero columns dominate. In this paper, we prove the conjecture for $B$
and all $1\le k\le n$.

\subsection{Main result}

For integers $1\le\ell\le m$, let $S(m,\ell)$ be the number of partitions of
the set $\{1,\ldots,m\}$ into $\ell$ nonempty subsets, that is,
\[
 S(m,\ell)=\frac1{\ell!}\sum_{j=0}^{\ell}(-1)^{\ell-j}\binom \ell j\,j^m .
\]

\begin{theorem}\label{main}
Let $B$ be an $n\times n$ random matrix with independent Bernoulli$(1/2)$
entries. There is an absolute constant $c>0$ such that
\begin{equation}\label{binary}
 \Prob[\rank(B)\le n-k]
 =\kappa_{n,k}\,S(n+1,n-k+1)\,2^{-nk}\big(1+O(e^{-c\sqrt n})\big),
 \qquad \forall\,1\le k\le n,
\end{equation}
where $\kappa_{n,k}=2$ for $k\le n-2$ and $\kappa_{n,k}=1$ for
$k\in\{n-1,n\}$.
\end{theorem}

The main term in~\eqref{binary} counts coincidences between rows or between
columns. Add a zero row to $B$ and partition the $n+1$ rows into classes of
equal rows. If $B$ has exactly $n-k$ distinct nonzero rows, then there are
$n-k+1$ classes. Each of the $S(n+1,n-k+1)$ partitions into $n-k+1$ classes
has probability $(1+o(1))2^{-nk}$, since $k$ of the rows are determined by
the others. For $k=1$, for example, $S(n+1,n)=n+\binom n2$ counts the $n$
choices of a zero row and the $\binom n2$ choices of two equal rows. The
columns give the same contribution, and hence $\kappa_{n,k}=2$ for
$k\le n-2$. If $n-k\le1$, then $B$ has at most $n-k$ distinct nonzero rows
if and only if it has at most $n-k$ distinct nonzero columns. The two
contributions then come from the same matrices, and $\kappa_{n,k}=1$.
Theorem~\ref{main} therefore proves the conjecture of Jain, Sah and Sawhney
for $B$ and all $1\le k\le n$.

Theorem~\ref{main} is stronger than~\eqref{rate}. A partition of $n+1$
elements into $n-k+1$ classes is obtained from single elements by merging
two classes $k$ times. Hence $1\le S(n+1,n-k+1)\le(n+1)^{2k}$, and
Theorem~\ref{main} implies that
\[
 \Prob[\rank(B)\le n-k]=2^{-nk+O(k\log n)},
 \qquad \forall\,1\le k\le n.
\]
In particular, \eqref{rate} holds uniformly for $1\le k\le n$, as
conjectured in~\cite{HKSS}.

\begin{remark}\label{error}
The proof also gives the order of the error in~\eqref{binary}. Put $r=n-k$.
For $1\le k\le n-3$ and $n$ sufficiently large the relative error lies
between $e^{-C(r+n/r)}$ and $e^{-c(r+n/r)}$, where $0<c<C$ are absolute
constants. It is thus largest when $r$ is of order $\sqrt n$.
\end{remark}

\begin{remark}\label{smallk}
For $k=o(\sqrt n)$ the main term can be simplified. There are
$(1+O(k^2/m))(m^2/2)^k/k!$ ways to choose $k$ disjoint pairs from $m$
elements. On the other hand, choosing a spanning tree in each class we see
that $S(m,m-k)\le\binom{\binom m2}k\le(m^2/2)^k/k!$. Hence
Theorem~\ref{main} gives
\begin{equation}\label{small}
 \Prob[\rank(B)\le n-k]
 =(1+o(1))\,\frac2{k!}\Big(\frac{n^2}2\Big)^k2^{-nk}
 \qquad\text{for }k=o(\sqrt n).
\end{equation}
We compare this with earlier results. The preprint~\cite{Rem} is discussed
in Section~\ref{related}.
\begin{enumerate}
\item For $k=1$, our results cover Corollary~1.2 of Hu, Song and
Wu~\cite{HSW} for Bernoulli and Rademacher matrices and improve the relative
error from $O_\eps(n^{-1+\eps})$, for every $\eps>0$, to $O(e^{-cn})$.
Indeed, since $2S(n+1,n)=n(n+1)$ and $2S(n,n-1)=n(n-1)$, we obtain from
Theorem~\ref{main} and Remarks~\ref{error} and~\ref{signs} that
\begin{align*}
 \Prob[\rank(B)\le n-1]&=n(n+1)\,2^{-n}\big(1+O(e^{-cn})\big),\\
 \Prob[\rank(\Xi)\le n-1]&=2n(n-1)\,2^{-n}\big(1+O(e^{-cn})\big),
\end{align*}
where $\Xi$ is the Rademacher matrix in Remark~\ref{signs}.
\item For fixed $k\ge2$, Jain, Sah and Sawhney~\cite[Theorem~1.1]{JSS}
proved~\eqref{rate}. This leaves a factor $2^{o(n)}$ undetermined.
By~\eqref{small} the probability is
$(1+o(1))\frac{2^{1-k}}{k!}\,n^{2k}\,2^{-nk}$.
\item For $k=o(\sqrt{\log n})$, Song and Wang~\cite[Theorem~1.1]{SW}
proved~\eqref{rate}. This leaves a factor $2^{o(nk)}$ undetermined, whereas
\eqref{small} gives the probability up to a factor $1+o(1)$.
\end{enumerate}
For larger $k$ the earlier general bounds are of the form $e^{-cnk}$ with an
unspecified constant $c>0$ (see Section~\ref{related}).
\end{remark}

\begin{remark}\label{signs}
Our proof also applies to an $n\times n$ random matrix $\Xi$ with
independent Rademacher entries. Here we identify rows, and also columns,
which are equal up to sign, and zero rows do not occur. We obtain
\begin{equation}\label{sign}
 \Prob[\rank(\Xi)\le n-k]
 =\kappa_{n-1,k}\,S(n,n-k)\,2^{-(n-1)k}\big(1+O(e^{-c\sqrt n})\big),
 \qquad \forall\,1\le k\le n-1.
\end{equation}
For $k\le n-4$ the error has the same form as in Remark~\ref{error}. In fact,
if we multiply the rows and columns of a Rademacher matrix of order $n+1$
by signs so that its first row and column become positive, then its rank is
one plus the rank of a matrix with the same distribution as $B$ (see
Section~\ref{red}).
\end{remark}

\subsection{Related results}\label{related}

Bounds of the form $\Prob[\rank(A)\le n-k]\le e^{-cnk}$, in which the
constant $c$ is not explicit, have been proved for several classes of
random matrices $A$. Rudelson~\cite{Rud}, Hunter, Kwan, Sauermann and
Sawhney~\cite{HKSS} and Polavarapu~\cite{Pol} treat independent entries,
Han~\cite{Han} and the authors~\cite{LYY} symmetric matrices, and the
authors~\cite{LYYd} adjacency matrices of dense random regular digraphs.
For such digraphs with independent random signs on the edges
see~\cite{LSYY}. In a different direction, the rank
of a sparse random graph is with high probability determined by local
dependencies such as isolated vertices; see Costello and Vu~\cite{CV} and
Glasgow, Kwan, Sah and Sawhney~\cite{GKSS}.

By November~23, 2026, we had written a first draft containing both the
uniform exponential rate~\eqref{rate} and the sharp asymptotics of
Theorem~\ref{main}. We obtained both results independently of
Remahl~\cite{Rem}, whose first two versions appeared on December~16 and
December 28, 2026, respectively (see Section~1.1 in Part~A of~\cite{Rem}).
He considers $m\times n$ sign matrices with $m\le n$. The first version
contains the rate, together with a formal verification in Lean. The second
version also gives the leading term of the probabilities of rank $r$ and of
rank at most $r$, uniformly for $1\le r<m\le n$ (now Theorem~1.2 in Part~A
of~\cite{Rem}). For square matrices this is~\eqref{sign} with an unspecified
error $o(1)$. More precise errors are given there in several ranges of $r$
(Theorems~12.3 and~12.4 and Proposition~12.5). The main tools in his proof
of the rate are a Fourier estimate for the completions of a nonsingular
minor and kernel equations modulo powers of two. We obtain the rate by a
change of basis (Section~\ref{many}).

In the proof of Theorem~\ref{main} we also use equations modulo powers of
two. Our proofs have been revised since the first draft. The collision bound
and the maximality argument in the proof of Lemma~\ref{core} also appear
in~\cite{Rem}, as we indicate there. In view of the overlap
with~\cite{Rem}, we are making this preliminary version available earlier
than originally planned.
We intend to improve the exposition in a subsequent version.

\subsection{Notation}
In the proofs we write $r=n-k$.
Write $[m]=\{1,\ldots,m\}$, $Q_m=\{0,1\}^m$ and $H(V)=|V\cap Q_m|$
for $V\subseteq\R^m$. Write $A_i$ for the $i$th column and $V_A$ for the
column space of $A$. Ranks and spans are over $\R$ unless otherwise
stated. The binary span is taken over $\F$. Random binary and sign
matrices have independent entries uniform on $\{0,1\}$ and $\sg$,
respectively. We use $\log$ for logarithms to base two and $\ln$ for
natural logarithms. We write $f\asymp g$ if $f=O(g)$ and $g=O(f)$, and
$e^{-\Theta(t)}$ for a quantity between $e^{-Ct}$ and $e^{-ct}$, where
$0<c<C$ are absolute constants. The
constants $c,C$ may change from line to line. Subscripts on $O(\cdot)$
indicate parameters on which the implied constant may depend.

\subsection{Organization}
In Section~\ref{red} we prove the lower bound and reduce
Theorem~\ref{main} to an upper bound for the number of matrices of rank
exactly $r$ with more than $r$ distinct nonzero rows and more than $r$
distinct nonzero columns (Proposition~\ref{split}). We distinguish two
cases, according to the number of binary points in the column space and in
the row space. Sections~\ref{inverse} and~\ref{large} treat the case in
which one of these spaces contains many binary points, and
Sections~\ref{many}--\ref{extra-sec} the other case. Section~\ref{many} contains
the change of basis and Section~\ref{coversec} the equations modulo powers
of two. They are combined in Section~\ref{rest}, using an estimate for
adding a row which is proved in Section~\ref{last} together with the case
of bounded ranks. For bounded $k$ we also need that the span of $r$ random
columns rarely contains a further binary point. This is proved in
Section~\ref{extra-sec}.

\section{Reduction to exact rank}\label{red}

\subsection{Counting the partitions}
Put $r=n-k$ and $L_r=2^{nr}S(n+1,r+1)$. Let $E_r$ be the event that $B$
has at most $r$ distinct nonzero rows or at most $r$ distinct nonzero
columns. On this event $\rank(B)\le r$. Adjoin a label for the zero
column to the $n$ column indices. Partition the $n+1$ labels into
$r+1$ parts, assign zero to the part containing the new label and an
arbitrary column to each other part. This gives $L_r$ assignments
and covers the column event in $E_r$, since a partition into fewer
parts can be refined. For a proportion $1-O(n^2 2^{-n})$ the free
columns are distinct and nonzero, and the partition is then unique.

The row event has the same size. Given both partitions, $r^2$ bits
suffice to specify $B$. For $3\le r<n$ the intersection thus has
size at most
\[
 L_r S(n+1,r+1)2^{-kr}
 \le L_r\min\{(n+1)^{2k},\tbinom nr(r+1)^k\}2^{-kr}
 = O(2^{-3n/4})L_r .
\]
For $r\ge8\log(n+1)$ count $k$ successive mergers and use $kr\ge n-1$.
Otherwise choose a representative of each nonzero part and use
$r-\log(r+1)\ge1$. Thus $|E_r|=(2+O(2^{-3n/4}))L_r$, identifying
events with sets of matrices.

At rank two, three distinct nonzero rows must restrict to $10,01,11$
on two basis columns. A linear form taking values in $\{0,1\}$ at
all three points is zero or a coordinate. Hence every matrix of rank
two belongs to $E_2$. This is clear for ranks zero and one. Writing
$S=S(n+1,3)$, the exact count at rank two is
\[
 2S(2^n-1)(2^n-2)-6S^2 ,
\]
since there are six invertible binary tables of order two on the
nonzero row and column classes. Since $S\sim 3^n/2$, the overlap
contributes $-3S/4^n$ to the relative error in~\eqref{binary} at $r=2$.
The terms from ranks zero and one are smaller by an exponential factor.

For $3\le r<n$ it suffices to show that
\begin{equation}\label{target}
 \#\{B:\rank(B)=r,\ E_r^c\}=L_r e^{-\Theta(r+n/r)}
\end{equation}
with the count on the left much larger than $2^{-3n/4}L_r$.
Indeed $L_{r-1}/L_r\le(n+1)^22^{-n}$ by merging two parts.
The upper bound in~\eqref{target} at the smaller ranks then gives
$O(n^22^{-n})L_r$ matrices of rank less than $r$. Thus for either
rank $r$ or rank at most $r$, the excess over $2L_r$ is the count
in~\eqref{target} up to $O(2^{-3n/4})L_r$.

For signs, multiply rows and columns of an $(n+1)\times(n+1)$
Rademacher matrix by signs to make its first row and column all ones.
Given the original first row and column, the other entries remain
independent signs. Thus the resulting matrix has the distribution of
\[
 \begin{pmatrix}1&\mathbf 1^{\tr}\\ \mathbf 1&\mathbf 1\mathbf 1^{\tr}-2B\end{pmatrix}.
\]
Its rank is $1+\rank(B)$. This normalization goes back to Williamson;
see Ziegler~\cite[Proposition~11]{Zie}. It gives~\eqref{sign}. The form
of the error is the same, since $(r-1)+(n-1)/(r-1)\asymp r+n/r$ for $4\le r<n$.
The number of column classes up to sign is one plus the number of
distinct nonzero columns of $B$, and likewise for rows.

\subsection{The lower bound}
For $3\le r\le n/2$ one column will raise the rank and separate
two equal rows. In the first $n-1$ columns take $r-1$ distinct
nonzero rows. Require row one to be zero and rows two and three
to be equal and nonzero. Identifying the latter two gives $S(n-1,r)$
partitions, of which $S(n-2,r)\le S(n-1,r)/r$ put them in the zero
class. Of the $2^{(r-1)(n-1)}$ ways to fill the free rows, take those
for which the first $r-1$ columns are independent over $\F$ and
column $r$ is nonzero and different from them. The proportion is at least
$(1-r/2^{r-1})\prod_{i\ge1}(1-2^{-i})\ge c$.
Start the last column with $1,0,1$ and fill its other $n-3$ entries
arbitrarily. We now have rank $r$ and at least $r+1$ distinct nonzero
rows and columns. Deleting this column recovers the partition.
Dividing by $L_r$ gives a lower bound of
\[
 c2^{-r}\frac{S(n-1,r)}{S(n+1,r+1)}
 \ge c' r^{-3}2^{-r-2(n-1)/(r+1)} .
\]
Indeed, merging the two smallest parts gives
$S(m,r+1)\le r2^{2m/(r+1)}S(m,r)$, since we need only specify
which part to split and how. Use this with $m=n-1$ in two steps
of the Stirling recurrence, together with
$S(m,r-1)\le\binom r2S(m,r)$. By convexity
$r+2(n-1)/(r+1)\le n/2+4$ in this range.

For $r>n/2$ partition the $n+1$ column labels into $r+2$ parts.
In order of first occurrence give the nonzero parts the columns
$v_1,\ldots,v_r,v_1+v_2$. There are $3^n2^{n(r-2)}$ choices of
$v_1,\ldots,v_r$ with $v_1,v_2$ of disjoint support. A positive proportion are
independent over $\F$, by first requiring both disjoint columns
to be nonzero and then using the same product bound. The fraction
with a zero or repeated row is $O(n^22^{-r})$, since the rows are
uniform on $3\cdot2^{r-2}$ points. When both requirements hold we have rank $r$, $n$ distinct nonzero
rows and $r+1$ distinct nonzero columns. This gives at least
\[
 c(3/4)^n\frac{S(n+1,r+2)}{S(n+1,r+1)}
 \ge c(3/4)^n/\tbinom{r+2}2
\]
in units of $L_r$, by merging two parts. In both ranges the lower
bound is at least $e^{-C(r+n/r)}$ and exceeds $2^{-3n/4}$ by an
exponential factor. Matrices of these two kinds also give the next terms
after the leading one in~\cite[Part~A, Theorems~12.2 and~12.3]{Rem}.

\subsection{The two sections}
We call $V_B\cap Q_n$ the column section of $B$ and $V_{B^\tr}\cap Q_n$
its row section. At rank $r$ a section has at most $2^r$ points, since $r$
suitable coordinates determine a point of the space; see
Odlyzko~\cite{Odl}. The sections with $2^r$ points are the linear case of a
result of Graham and Rothschild (see the proof of Corollary~12
in~\cite{GR}). All the others have at most $\frac34\,2^r$ points by a
theorem of Melo and Winter~\cite[Theorem~3.1]{MW}. We recall the short
argument at the end of this section. Write
\[
 N=n+1,\quad d=r+1,\quad L=2^r,\qquad
 h_C=H(V_B),\quad h_R=H(V_{B^\tr}).
\]
For signs we count opposite points as one. A sign point of first
coordinate one in the normalized column space is precisely
$(1,\mathbf1-2x)$ with $x\in V_B\cap Q_n$. Thus $h_C$ and $h_R$
count the pairs in the two sign spaces. A type is a row or column
up to sign. Each binary matrix corresponds to $2^{2N-1}$ sign
matrices, so counts divided by $L_r$ for bits agree with counts
divided by
\[
                         2^{Nd+k}S(N,d)
\]
for signs. We use these units throughout.

Choose $d$ free coordinates in a sign space of dimension $d$.
A linear form which is not a signed coordinate takes sign values
on at most three quarters of the assignments. Indeed fix all but
two signs with nonzero coefficients. There are at least three
different sums among the four choices. A form with at most one
nonzero coefficient is immediate. Thus $h_C=L$ exactly when
there are $d$ row types. At rank $r$ we have
\[
                    E_r^c=\{h_C<L,\ h_R<L\}.
\]
We call a section \emph{large} if its number of pairs is at least
$L2^{-\Lambda}$, where $\Lambda=(\log d)^3$.
We first work with sufficiently large $d$. Bounded $d$ is treated
in Section~\ref{last}.

\begin{proposition}\label{split}
In the above units the count at exact rank $r$ outside $E_r$ is
\begin{enumerate}
\item at most $\exp(-c(d+N/d))$ if at least one section is large,
\item at most $\exp(-c\min(n,r\log r+n/r))$ if neither is large.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{main}]
First let $3\le r<n$. Both bounds in Proposition~\ref{split} give the
upper bound in~\eqref{target}. For bounded $r$ see Section~\ref{last}.
Together with the lower bound this proves~\eqref{binary} for
$1\le k\le n-3$ and Remark~\ref{error}, since $r+n/r\ge2\sqrt n$. For
$r=2$ the exact count above gives~\eqref{binary} with a relative error of
$O((3/4)^n)$. There are $(2^n-1)^2$ matrices of rank one, and only the zero
matrix has rank zero. Since $L_1=2^n(2^n-1)$ and $L_0=1$, this
proves~\eqref{binary} for $k=n-1$ and $k=n$, where $\kappa_{n,k}=1$. By the
normalization above we also obtain the assertions of Remark~\ref{signs}.
\end{proof}

\section{An inverse estimate for several targets}\label{inverse}

Let $x$ be uniform on $\sg^b$ and fix a nonempty set $\Omega\subseteq\sg^w$.
For a real $w\times b$ matrix $G$ of rank $w$ put
\[
  \theta_G=\Prob[Gx\in\Omega],\qquad \theta_0=2^{-w}|\Omega|.
\]
Fixing all signs except those on a basis of columns gives
$\theta_G\le\theta_0$. Suppose we have a better bound $\theta_G\le\rho$.
What do we lose in summing $\theta_G^M$ over $G$?
We require the $x$ with $Gx\in\Omega$ to span $\R^b$, since otherwise
we could change $G$ off their span. For $w=1$ this is close to the
counting problem in inverse Littlewood--Offord theory; see Tao and
Vu~\cite[Chapter~7]{TVBook} and Ferber, Jain, Luh and
Samotij~\cite{FJLS}.

\begin{lemma}\label{sumG}
Let $\ell=b^{1/30}$, $1\le w\le\ell$ and $M\ge b$. For $b$ sufficiently
large and $\theta_0/\ell\le\rho\le\theta_0$ we have
\begin{equation}\label{levelsum}
 \sum_{2^{-\ell}\theta_0\le\theta_G\le\rho}\theta_G^M
       \le 2^{b^{2/3}}\rho^M ,
\end{equation}
where $G$ has rank $w$ and $\spn\{x\in\sg^b:Gx\in\Omega\}=\R^b$.
\end{lemma}

The idea is to fix a few columns of $G$ which determine a finite
set $A$ containing $2G_i$ for every remaining column. Since each
such column has at most $|A|$ choices, it suffices to show that
$|A|\theta_G\le\rho$ and to count the choices of the fixed columns.

\begin{proof}
We use counting measure on $\R^w$. Start with a basis $I$ of columns and put
\[
 f(y)=\Prob\Big[y+\sum_{i\in I}x_iG_i\in\Omega\Big],\qquad
 g=f^{p/2},\quad p=2\ell+2,\quad t=\lfloor b^{1/10}\rfloor .
\]
Adjoining a column to $I$ replaces $f$ by the average of two translates.
At every step $\sum f=2^w\theta_0$ and $\theta_G\le\max f\le\theta_0$.
Hence $\theta_G^p\le\sum f^p\le 2^w\theta_0^p$.

Write $\tau_a g(y)=g(y-a)$. As long as possible adjoin a column
$G_i$ with $\|g-\tau_{2G_i}g\|_2>\|g\|_2/t$. By convexity of
$u^{p/2}$ and the parallelogram identity, $\sum f^p$ decreases by
at least $\frac14\|g-\tau_{2G_i}g\|_2^2$. Thus
$|I|\le w+4t^2(w+p\ell)=O(b^{4/15})$. At the end every remaining
$2G_i$ belongs to
\[
 A=\{a:\|g-\tau_a g\|_2\le\|g\|_2/t\}.
\]

\question{How large can $A$ be?}
The set $A$ is finite since $g$ has finite support.
Put $h=\dim(\spn(A))$. If $h=0$ then $A=\{0\}$. Suppose $h>0$.
On each coset of $\spn(A)$ the sum of $f$ is at most $2^h\theta_0$,
since $w-h$ columns of $I$ are independent in the quotient.
For any sum $a$ of $t$ members of $A$, the triangle inequality gives
$\langle g,\tau_ag\rangle\ge\|g\|_2^2/2$. Sum over $tA$ and apply
Cauchy--Schwarz on each coset $U$, using
$(\sum_U g)^2\le(\sum_U f)(\sum_U f^{p-1})$. By H\"older's inequality,
\[
 \tfrac12 |tA|\sum f^p
 \le 2^h\theta_0\sum f^{p-1}
 \le 2^h\theta_0(2^w\theta_0)^{1/(p-1)}
                    \left(\sum f^p\right)^{(p-2)/(p-1)} .
\]
Thus $|tA|\theta_G\le2^{h+2}\theta_0$, since $2^w\theta_0/\theta_G\le2^{2\ell}$.
Choose $v_1,\ldots,v_h\in A$ of maximum volume. In this basis all
coordinates of points in $A$ have modulus at most one. The translates
$A+3\sum n_i v_i$ for integers $0\le n_i\le(t-1)/(3h)$ are disjoint
and lie in $tA$. Hence, for $1\le h\le\ell$,
\[
 |A|\theta_G\le 4\left(\frac{6h}{t-1}\right)^h\theta_0
 \le\theta_0/\ell\le\rho .
\]

\question{How many choices are there for $G_I$?}
Here we argue as Hu, Song and Wu in~\cite[proof of Lemma~3.3]{HSW}.
Take a maximal set $J$ of columns with distinct subset sums.
Some atom of $Gx$ has mass at least $2^{-w-\ell}$, and none has
mass greater than $2^{-|J|}$. Thus $|J|\le w+\ell$. By maximality
every remaining column is a difference of two subset sums, as in
the proof of Lemma~4.35 of Tao and Vu~\cite{TVBook}. Write
$G=G_JP$, where $P_J$ is the identity and the entries of $P$ are
$0,\pm1$.

Since $P_J$ is the identity and the admissible $x$ span $\R^b$,
we can choose $|J|$ independent vectors $Px$ among their images.
These vectors in $\Z^{|J|}\cap[-b,b]^{|J|}$ and the corresponding
$Gx$ determine $G_J$. Specifying them, $I,J$ and $P_I$ takes
$O((|I|+\ell)^2\log b)=o(b^{2/3})$ bits and determines $A$.
For each such choice there are at most $|A|^{b-|I|}$ matrices,
each contributing at most $(\rho/|A|)^M$. Since $M\ge b$,
their sum is at most $\rho^M$.
\end{proof}

\section{Counting the large sections}\label{large}
Let $V$ be the $d$-dimensional column space of a sign matrix.
Suppose it contains $2^{d-\lambda}$ sign points, $0\le\lambda\le\Lambda$.
For bounded $\lambda$ the number of such spaces was estimated by Hu, Song
and Wu~\cite[Theorem~3.1]{HSW}. They write the space as a graph over free
coordinates and show that, outside a bounded set of these, each of the
other coordinates depends on at most one of them. Here $\lambda$ may grow
with $d$, and we have to sum a high power of the number of sign points.
We wish to apply Lemma~\ref{sumG}, but there may be too many independent
forms on the free coordinates. We first pass to a subspace containing
almost all the sign points. We shall recover the missing directions
from columns of the matrix.

\begin{lemma}\label{core}
There is a subspace $U\subseteq V$, spanned by sign points, with
\[
  |U\cap\sg^N|\ge (1-d^{-4})\,2^{d-\lambda},\qquad
  b=\dim(U)\ge d-\lambda-1 .
\]
We can take $b$ free coordinates on $U$ such that the remaining
coordinates, apart from signed copies of the free ones, span a
space of linear forms of dimension $O((\log d)^6)$.
\end{lemma}

\begin{proof}
Write $V=\{(x,Fx):x\in\R^d\}$, and let $S$ consist of the sign
inputs for which $Fx$ is a sign vector. We first show that
$F=B_0+R$ where each row of $B_0$ is zero or a signed coordinate
and $m=\rank(R)=O(\lambda)$.

Choose a largest set of $\ell$ rows admitting two nonsingular
$\ell\times \ell$ minors on disjoint columns. For independent signs the
two blocks give independent sums $Y_1,Y_2$. With primes indicating
independent copies, Cauchy--Schwarz gives
\[
 \Prob[Y_1+Y_2=Y'_1+Y'_2]\le(3/8)^\ell,
\]
since the squares of the probabilities of the values of each difference sum
to $(3/8)^\ell$.
Fix the other inputs and apply Cauchy--Schwarz to the $2^\ell$
possible targets. Then $2^{-\lambda}\le(3/4)^{\ell/2}$, so
$\ell=O(\lambda)$. Compare the estimate for disjoint bases
in~\cite[Theorem~1.10]{FJZ}. This step and the use of the maximality
of $\ell$ in the next one are also in~\cite[Part~A, Appendix~E.1]{Rem}.

Eliminate each other row on the first minor and, separately,
on the second. At least one remainder uses at most one coordinate
outside the $2\ell$ columns. Otherwise two different new columns
would extend the two minors. When this coordinate has coefficient
of modulus one, use it with its sign in $B_0$. In every other
case use zero. If the coefficient is nonzero and has modulus
different from one, the sign is determined by the $2\ell$ inputs and
$\ell$ outputs already chosen, since both signs cannot work.
If there are $u$ such distinct positions, $|S|\le 2^{d-u+\ell}$.
Thus $u\le\lambda+\ell$. The rows of $R$ lie in the span of the
$\ell$ selected rows and $2\ell+u$ coordinate vectors, as claimed.

On $S$ the vector $Rx$ takes at most $3^m$ values, since each of
$m$ independent rows takes values in $\sg$ or in $\{0,\pm2\}$.
Keep the values taken at least $|S|/(3^m d^4)$ times. Let $U$ be
the span of the corresponding $(x,Fx)$. We lose at most a fraction
$d^{-4}$ of the points, and $2^{\dim(U)}\ge(1-d^{-4})2^{d-\lambda}$.

If $Rx=y$ and $y_i\ne0$, a coordinate used by row $i$ of $B_0$
has its sign prescribed, since $(B_0x)_i+y_i=\pm1$. For each
kept $y$ at most $\lambda+m\log 3+4\log d$ distinct signs can
be prescribed in this way. Take a basis from the kept values.
Every row nonzero on some kept value is nonzero on a basis value,
so at most $m(\lambda+m\log 3+4\log d)$ coordinates occur in all.
Choose $b$ free coordinates on $U$ among the inputs. Apart from
signed copies, all coordinates lie in the span of these prescribed
coordinates, the $d-b$ other inputs and the rows of $R$, restricted to $U$.
\end{proof}

\subsection{Completing the basis}
We prove the first part of Proposition~\ref{split}. Continue to
work with a large column section. Fix a choice of $U$ as in
Lemma~\ref{core} for each $V$, and write
$a=d-b$, $\theta=2^{-b}|U\cap\sg^N|$ and $\delta=d^{-4}$.
Among the actual columns choose $a$ whose images form a basis
of $V/U$. These columns and $U$ determine $V$, so the number
of matrices for this $U$, summed over all $V$ giving it, is at most
\begin{equation}\label{lift}
        \binom Na 2^{Na}
               \left(\frac{2^b\theta}{1-\delta}\right)^{N-a}.
\end{equation}

How many choices are there for $U$? Write its coordinates as
linear forms on the $b$ free coordinates. Let $w$ be the rank
of the forms which are not signed coordinates. If $w=0$ then
$\theta=1$ and there are $2^{N-b}S(N,b)$ choices, one for each
partition with signs taken up to reversal on each part.

For $w>0$ take a basis of these forms and let $G$ be their matrix.
Every form other than a signed coordinate is a linear function of $Gx$.
Let $\Omega\subseteq\sg^w$ consist of the $y$ for which all these
functions take signs. Then $\theta=\theta_G$ in
Section~\ref{inverse}, and $\Omega$ spans $\R^w$ since the
admissible $x$ span $\R^b$. In particular
$\theta_0\ge\theta_G\ge2^{-\Lambda-1}$.

There are at most $2^{O(w^3)}$ choices for $\Omega$, by an argument of
Fiorini, Macchia and Pashkovich~\cite[Section~4]{FMP}. Indeed each
condition $f(y)^2=1$ is linear in $(1,(y_i y_j)_{i<j})$ on signs.
The span of these vectors for $y\in\Omega$ determines $\Omega$,
and a basis uses only $O(w^2)$ such $y$.

There are at most $2w/\theta_0$ linear forms taking sign values
on $\Omega$. The table of their values has rank $w$, since it
includes the coordinate forms and $\Omega$ spans $\R^w$. For a sign table of rank $w$ with $u$ distinct rows
and $v$ distinct columns up to sign we have
\begin{equation}\label{walsh}
                             uv\le w2^{w-1}.
\end{equation}
Normalize the first row and column as in Section~\ref{red}.
The binary table has rank at most $w-1$ modulo two by the
minor criterion. Factoring it over $\F$ writes the sign table
as a submatrix of the Walsh matrix of order $2^{w-1}$. The labels
are distinct. The sum of the squared singular values is $uv$,
and each is at most $2^{w-1}$. This gives \eqref{walsh}, the
binary scalar product bound of Kupavskii and Weltge~\cite{KW}. The last
step is Lokam's lower bound for the rank of a submatrix of a Hadamard
matrix~\cite[Corollary~2.7]{Lok}; see also de
Wolf~\cite[Theorem~1]{dW}.
For $\Omega$ use $u\ge|\Omega|/2$ and count both signs of each form.

For given $G,\Omega$ choose the $i$ positions not occupied by
signed copies. Partition the other positions into $b$ classes,
ordered by first occurrence and oriented positively there. This
only changes the order and signs of the inputs to $G$, already
allowed in Lemma~\ref{sumG}. As $S(N-i,b)\le b^{-i} S(N,b)$,
the number of possibilities is at most
\[
 \sum_i\binom Ni (2w/\theta_0)^i 2^{N-i-b} S(N-i,b)
        \le 2^{N-b}S(N,b)(1+w/(b\theta_0))^N.
\]

\topic{Summing over the spaces}
Multiply by~\eqref{lift} and divide by $2^{Nd+k}S(N,d)$. A signed
partition alone gives the bound
\begin{equation}\label{densecost}
 C_a=\binom Na 2^{a-ab}\frac{S(N,b)}{S(N,d)}(1-\delta)^{-(N-a)} .
\end{equation}
For $w>0$ and fixed $\Omega$ the bound is $C_a$ times
\[
  \left(1+\frac{w}{b\theta_0}\right)^N\sum_G\theta_G^{N-a}.
\]
No row of $G$ is a signed coordinate. Hence
$\theta_G\le\rho=\min(\theta_0,3/4)$. As $\rho\ge3\theta_0/4$
and $w,\Lambda+1\le b^{1/30}$ for large $d$, we may apply
\eqref{levelsum} with $M=N-a=b+k$. The last display is at most
\[
 2^{b^{2/3}}\rho^{-a}
      \left(\rho+\frac{w\rho}{b\theta_0}\right)^N
 \le 2^{b^{2/3}}\rho^{-a}(3/4+w/b)^N .
\]
Here $a\le\Lambda+1$, $w=O((\log d)^6)$ and $\rho\ge2^{-\Lambda-1}$.
Also $S(N,b)/S(N,d)\le N^{2a}$ by merging parts. Thus $C_a$,
$\rho^{-a}$ and the number of choices of $a,w,\Omega$ are at most
$2^{o(N)}$. The total for $w>0$ is therefore $2^{-\Omega(N)}$.

For $w=0$ we have $a\ge1$, since $a=0$ gives $d$ row types.
If $N\le2d\ln d$, use the merger bound. Otherwise at least half
the maps from $[N]$ to $[d]$ are onto, giving
$S(N,b)/S(N,d)\le2d^a(1-a/d)^N$.
In either case~\eqref{densecost} gives
\[
 C_a\le \exp\big(-(1-o(1))a(d\ln2+N/d)\big),
\]
since $\log N=o(d+N/d)$ and $\delta=d^{-4}$. Sum over $a$ and
transpose to obtain the first bound of Proposition~\ref{split}.

\section{Keeping a prescribed set of rows}\label{many}
Suppose that we have chosen $r$ independent columns $A$ of
a matrix of rank $r$. If $h$ points of the cube lie in their
span, we can fill the remaining $k$ columns in $h^k$ ways.
How much does it cost to have so many choices?

We return to binary coordinates. We use the change of basis
of Kahn, Koml\'os and Szemer\'edi~\cite{KKS} and Tao and Vu~\cite{TV}
with a common parity test on the new columns. For large corank a part of
the basis was replaced in this way by Hunter, Kwan, Sauermann and
Sawhney~\cite[proof of Claim~2.3]{HKSS}, by
Polavarapu~\cite[Claim~4.4]{Pol}, and by the
authors~\cite[Section~4]{LYY}, \cite[Section~6]{LYYd}.

\subsection{Changing the basis}
Let $A$ be a uniform binary $n\times r$ matrix and write
$V_A$ for its column space. Put $h(A)=|V_A\cap Q_n|$ when
$\rank(A)=r$, and put $h(A)=0$ otherwise.
Let $\pi$ retain a prescribed set of $m\ge r$ coordinates.
We shall require that each omitted coordinate on $V_A$ be
a linear combination of the retained ones with odd
denominators. In particular $\pi$ is injective on $V_A$.
On binary points we can also recover the omitted coordinates
by the same linear combinations modulo two.

\begin{lemma}\label{retained}
For any $T\subseteq Q_m$ and $H\ge1$, the probability that
the above requirement holds and
\[
              h(A)\ge H,\qquad \pi(V_A\cap Q_n)\subseteq T
\]
is at most
\[
             C^r\left(\frac{|T|}{2^m}\right)^r
                    \left(\frac{Cr^2}{H}\right)^{n-m}
\]
for an absolute constant $C$.
\end{lemma}

\begin{proof}
For $H<512r^2$, inspect the $r$ columns on the prescribed rows
and take $C\ge512$. Suppose $H\ge512r^2$. Our aim is to save about $\log(H/r^2)$ bits
on each omitted row. We do this by replacing some columns
by new ones which are independent over $\R$ but satisfy
common parity equations.

Fix a matrix in the event. Among the nonzero subspaces of
$V_A$ spanned by cube points, choose $W$ maximizing the number
of nonzero cube points per dimension. Break ties in a fixed
order. Let $S=(W\cap Q_n)\setminus\{0\}$,
$\ell=|S|$ and $w=\dim(W)$. Applying maximality to $V_A$ and
to the span of $S\cap U$ gives
\[
 \frac \ell w\ge\frac{h(A)-1}{r},\qquad
         |S\cap U|\le\frac \ell w\dim(U)\quad(U\subset W).
\]
Subspaces with these two properties were used by Hopkins, Kane, Lovett
and Mahajan~\cite[Corollary~4.20]{HKLM}.
Scan the columns of $A$ in order and keep a column if its image
in $V_A/W$ is independent of those already kept. This leaves
$r-w$ columns.
In the other positions insert a basis from $S$ whose
members $x$ all satisfy $F\pi x=0$ over $\F$, where $F$ is
a uniform $g\times m$ binary matrix and
\[
       g=\lfloor\log(H/(256r^2))\rfloor,\qquad \alpha=2^{-g}.
\]
The same $F$ must leave enough points outside every
proper subspace met in choosing a basis.

\question{How many bases remain?}
Identify $W$ with $\R^w$. We use a simple form of the
normalization in Barthe's work~\cite{Bar}. For the greedy choice of a
basis below compare~\cite[Lemma~4.19]{HKLM}. There are
positive $a_x$ such that, for $G=\sum_{x\in S}a_x x x^\tr$,
\[
                      a_x x^\tr G^{-1}x\le 2w/\ell .
\]
Indeed, put $\lambda=w/\ell$. Start with all weights one
and halve any violating weight. By the determinant lemma
this multiplies $\det(G)/\prod_x a_x^\lambda$ by at most
$(1-\lambda)2^\lambda<1$. Yet this ratio is bounded below.
Order the points by decreasing weight and keep independent
ones greedily. At least $\lambda i$ of the first $i$ are
kept, by the subspace bound. Summation by parts on the log
weights shows that the basis has weight product at least
$\prod_x a_x^\lambda$. Its term in Cauchy--Binet gives the
lower bound, the least squared determinant of a basis in $S$.

Set $z_x=\sqrt{a_x}\,G^{-1/2}x$. Since the labels $\pi x$
are distinct and nonzero, the indicators
$\xi_x=\ind_{\{F\pi x=0\}}$ are pairwise independent with
mean $\alpha$. Using $\sum_x z_xz_x^\tr=I_w$ we get
\[
 \E_F\left\|\sum_x(\xi_x-\alpha)z_xz_x^\tr\right\|_{\rm F}^2
 \le \alpha\sum_x\|z_x\|_2^4\le 2\alpha w^2/\ell\le\alpha^2/64 ,
\]
where the norm on matrices is the Frobenius norm and
$\alpha \ell\ge128w^2$. By Markov's inequality the norm is at
most $\alpha/2$ with probability at least $15/16$. On this
event $\sum_x\xi_x z_xz_x^\tr\ge\alpha I_w/2$. After $i$ independent
choices, take the trace on the orthogonal complement of
their transformed span. At least $\alpha \ell(w-i)/(4w)$
further points are available. Thus we have at least
$(\alpha \ell/(4e))^w$ ordered bases, by $w!\ge(w/e)^w$.

\topic{Counting in the two directions}
With probability at least $1/2$ we have this many bases,
at most $8\alpha|T|$ points of $T$ pass the equations, and
$F$ has rank $g$ on the binary span of $\pi S$. Indeed,
the expected number passing is at most $1+\alpha |T|
\le2\alpha |T|$. The binary span contains at least $\ell+1$ points.
Each nonzero combination of the equations vanishes on it
with probability at most $1/(\ell+1)$, giving a total failure
probability at most $2^g/\ell$.

Give each such replacement weight $h(A)^{-w}$. Each source
has mean total weight at least
$\frac12(\alpha w/(8er))^w$. Conversely, fix $F$, $w$ and
the retained positions. The output determines $V_A$, so
the omitted columns have at most $h(A)^w$ choices, of total
weight at most one. On the prescribed rows there are at most
$|T|^{r-w}(8\alpha|T|)^w$ outputs. The binary rank of $\pi S$
is at most $w$, by the minor criterion. Hence the new columns
have binary rank at most $w-g$ on these rows. Each omitted
row belongs modulo two to the span of the prescribed rows,
so it has at most $2^{r-g}$ choices. Compare the counts,
use $(r/w)^w\le e^{r/e}$ and sum over the choices of positions
and $w$. Since $\alpha\le512r^2/H$, this proves the lemma.
\end{proof}

To apply this with $m=r$, take a nonzero minor of $A$
in which the exponent of two is least. By Cramer's rule
all other rows have odd denominators in this basis.
Taking $T=Q_r$, summing over the row positions and grouping
$h(A)$ in dyadic intervals up to $2^r$, we obtain
\begin{equation}\label{rough}
 \E h(A)^{n-r}\le C^n(r+1)^{2(n-r)},\qquad
 \Prob\{\rank(B)=r\}\le C^n(r+1)^{2(n-r)}2^{-n(n-r)} .
\end{equation}
For the second bound choose the $r$ basis positions in the
square matrix $B$ and fill the other columns. Both bounds
hold also for $r=0,n$ with zeroth powers taken as one. In particular,
the second bound gives the rate~\eqref{rate} as $k=n-r\to\infty$.

\subsection{Completing the two sides in either order}
We count the same completions with two different weights.
Fix the positions of $r$ basis columns and of $r+s$ rows on which
they have rank $r$, with $s=\lfloor k/2\rfloor$ and $k\ge2$.
Given their intersection $P$, sum over all completions of
rank $r$. Then
\[
          \sum h_C^{-k}=2^{r(k-s)},\qquad
          \sum h_R^{-(k-s)}=h(P)^k .
\]
Indeed, in the first count fill the basis columns freely.
The $h_C$ choices at each of the other columns cancel their
weights. In the second count complete the prescribed rows
first. There are $h(P)$ choices at each new column. The
remaining rows now have $h_R$ choices each. Applying
H\"older with weights $(k-s)/k$ and $s/k$ gives
\[
        \sum h_C^{-(k-s)} h_R^{-s(k-s)/k}
                      \le 2^{r(k-s)^2/k} h(P)^s .
\]
Here $s$ is exactly the number of columns needed to complete
$P$ to a square. Thus \eqref{rough} applies when summing
over $P$.  Consequently,
for $h_R/2^r\le p_0$ and $h_C\le H$ the count divided by
$2^{nr}$ is at most
\begin{equation}\label{twoways}
                 2^{O(n+k\log r)}
                     \big(H p_0^{s/k}\big)^{k-s}.
\end{equation}
This includes the choices of positions. In particular,
if $h_R,h_C<2^{r/32}$, this is
$2^{-\,\Omega(kr)}$ as soon as $k$ exceeds a sufficiently
large absolute constant, since $s/k\ge1/3$.

\section{The multiplicities of the equations modulo powers of two}\label{coversec}
To use Lemma~\ref{retained} we need a small set $T$. There is
no saving if we first see the columns and then allow an
arbitrary set containing them. We shall cover the possible
sections by sets $T$ for which the sum of the probabilities
that all $r$ columns lie in $T$ is small. To count these sets we take
the coefficients of the equations at random, as in Tikhomirov's
inversion of randomness~\cite[Section~2]{Tik}; compare
also~\cite{FJLS}. Remahl~\cite[Part~A, Sections~5--9]{Rem} uses kernel
equations modulo powers of two in a similar way, with a maximal subgroup
in place of the maximal moduli below.

Let $m=r+j$. An integer relation on $V\subseteq\R^m$
is a vector in $\Z^m$ orthogonal to $V$. If it has an odd
coefficient, we can remove one coordinate and recover it
over $\R$ and modulo two. We call the relation \emph{short}
if the number of odd coefficients lies between one and
$Cj$, with $C$ as in the following proposition.

\begin{proposition}\label{cover}
Fix $D\ge1$ and $0<\varepsilon<1$. For some $C,c>0$
depending only on $D,\varepsilon$, for all sufficiently
large $r$ and $1\le j\le cr$, there is a family of subsets
$T$ of $Q_m$ with
\begin{equation}\label{covercost}
                    \sum_T(|T|/2^m)^r\le 2^{-Drj}.
\end{equation}
Suppose $V\subset\R^m$ has dimension $r$, is spanned by
binary points and has no short relation. If $V$ contains at least $2^{\varepsilon r}$ binary points,
then $V\cap Q_m$ is contained in one of the sets $T$.
\end{proposition}

We first give an elementary estimate for one equation.
Let $X_i$ be independent fair bits. If at least $\ell\ge1$ of the
integers $a_i$ are units modulo $q$, then
\begin{equation}\label{cyclic}
          \max_z\Prob\Big[\sum_i a_i X_i\equiv z\pmod q\Big]
                  \le 1/q+1/\sqrt \ell.
\end{equation}
Ju\v{s}kevi\v{c}ius and \v{S}emetulskis~\cite[Theorem~1]{JS} proved sharp
inequalities of this type in arbitrary groups by a similar induction.
We give the short argument. Add the $\ell$ terms with unit coefficients last. Write $S_b,S'_b$ for the sums of the
$b$ largest probabilities before and after one addition.
For $0<b<q$, a maximizing set after the addition meets its
translate by the new unit in $a<b$ places. Hence by concavity
\[
         2S'_b\le S_a+S_{2b-a}\le S_{b-1}+S_{b+1}.
\]
Subtract $b/q$ from $S_b$ and iterate. The differences are
at most one and vanish at $0,q$, so the difference at $1$
is bounded by the probability that a simple symmetric walk
from $1$ avoids $0,q$ for $\ell$ steps. Ignore $q$ and reflect
at the first visit to zero to get
$2^{-\ell}\binom \ell{\lfloor \ell/2\rfloor}\le1/\sqrt \ell$.

\begin{proof}[Proof of Proposition~\ref{cover}]
Write $V$ as the solution set of $j$ equations $(Px)_i=0$
with a common integer matrix $P$ and independent reductions modulo
two. Indeed choose a basis from the cube and a minor with
least exponent of two as before. On clearing odd denominators,
the coefficients on the other $j$ positions form the identity
modulo two.

\question{At which moduli should we test the equations?}
Take powers of two $M_i$, let $Q=\prod_i M_i$ and put
\[
        K(z)=Q\,\Prob_{x\in Q_m}\{(Px)_i=z_i\bmod M_i
                                        \quad(1\le i\le j)\}.
\]
The mean over $z$ is one. Start all the moduli at a large
fixed power of two $q=q(D,\varepsilon)$. We claim
$\max_z K(z)\le2^j$. With $C=q^2$ we can select $q^2$
disjoint blocks of $j$ coefficient columns, each invertible
modulo two. Indeed if the remaining columns fail to span
over $\F$, a nonzero combination of the equations has
odd coefficients only on the columns already selected,
contrary to our hypothesis.

Condition on the bits outside these blocks. Split the sum
of the blocks into two halves $Y,Z$. By Cauchy--Schwarz,
\[
 \Prob\{Y+Z=z\}\le
       \big(\Prob\{Y=Y'\}\Prob\{Z=Z'\}\big)^{1/2},
\]
where primes denote independent copies. Keep the larger
collision probability and repeat, splitting by the original
blocks and keeping all copies of a block together. At the
end we have $q^2$ independent copies of a single block, with
signs. Its matrix is invertible modulo $q$. After applying
the inverse we have $j$ independent sums, each of $q^2$
signed bits. By \eqref{cyclic} their joint probability at one
point is at most $(2/q)^j$, as claimed.

Choose $Q$ as large as possible subject to
\[
   M_i\ge q,\qquad Q\le 2^{m-\varepsilon r/2},
                 \qquad \max_z K(z)\le 2^j+m^{-2}\log(Q/q^j).
\]
Take $c$ small enough that the initial choice is allowed
and $j\le\varepsilon r/4$.
The largest power of two in the indicated range is impossible,
since there $\max_z K(z)\ge Q2^{\varepsilon r-m}>2^j+1$ by the
hypothesis on $V$. Hence doubling \emph{any} one
modulus must violate the last inequality.

Write $G=\prod_i\Z/(2M_i)\Z$ and let $G_i$ be the quotient
in which only modulus $i$ is doubled, the others remaining
$M_\ell$. Let $e_i$ be the element of $G_i$ with coordinate
$M_i$ at $i$ and zeros elsewhere. If $p_i$ is the distribution
of the sums in $G_i$, the increment at $z\in G_i$ is
\[
         2Q p_i(z)-Q\big(p_i(z)+p_i(z+e_i)\big)
                    =Q\big(p_i(z)-p_i(z+e_i)\big).
\]
Thus each of these $j$ differences has maximum greater
than $m^{-2}$.

For a fixed list of moduli we claim that at most a fraction
$2^{-10Dmj}$ of all coefficient arrays modulo the doubled
moduli have this property. To see why this suffices, take
for $T$ the zero set of each such array at the original
moduli for which $K(0)\le2^j+1$. There are at most $(m+1)^j$
lists of moduli and $|G|=2^jQ$. Thus
\[
  \sum_T (|T|/2^m)^r
      \le (m+1)^j\max_{Q\le2^m}
          (2^jQ)^m 2^{-10Dmj}\big((2^j+1)/Q\big)^r\le 2^{-Drj}.
\]

\topic{Translations which preserve several differences}
Each new column of coefficients gives a translation in every
quotient. We need to count the columns for which many of the
differences change little at the same time.

Take the $m$ coefficient columns independently and uniformly
in $G$. Let $g_{i,\ell}$ be the displayed increment as a function
of $z$ when we use just the first $\ell$ columns. For the next
column $u$ and $g=g_{i,\ell}$ we have
\[
        g_{i,\ell+1}=(g+\tau_u g)/2,\qquad \tau_{e_i}g=-g,
                \qquad \tau_u g(z)=g(z-u),
\]
using the image of $u$ in $G_i$. All norms on these groups
use uniform measure. Both the maximum norm and the $L^2$
norm decrease, with
\begin{equation}\label{drop}
  \|g_{i,\ell+1}\|_2^2=\|g\|_2^2-\tfrac14\|g-\tau_u g\|_2^2.
\end{equation}

For a set $I$ of indices with $g_{i,\ell}\ne0$, the probability
given the first $\ell$ columns that
\begin{equation}\label{near}
       \|g_{i,\ell}-\tau_u g_{i,\ell}\|_2\le\|g_{i,\ell}\|_2/q
                         \qquad(i\in I)
\end{equation}
is at most $q^{-|I|}$. Indeed fix the coordinates outside
$I$. Multiplication by $q$ is one-to-one on the remaining
lists satisfying \eqref{near}. Otherwise the difference
of two such lists has order $s$ with $2\le s\le q$.
Choose $i$ where this order is attained. In $G_i$,
multiplying the difference by $s/2$ gives exactly $e_i$,
as all other moduli have been halved. The triangle
inequality now gives
$2\|g_{i,\ell}\|_2\le(s/q)\|g_{i,\ell}\|_2$, a contradiction.
The image of multiplication by $q$ has the asserted fraction
of the original size.

\question{Why must many translations satisfy \eqref{near}?}
Put $a=\lfloor\varepsilon r/8\rfloor$ and $t=\lfloor\eta m\rfloor$
with $\eta>0$ sufficiently small in terms of $q,\varepsilon$.
We claim that, except with probability $2^{-\Omega(t^2)}$,
for every $i$,
\begin{equation}\label{ends}
 \|g_{i,m-2a}\|_\infty\le 2^{2t},\qquad
 \|g_{i,m}\|_\infty>m^{-2}\ \Longrightarrow\
                    \|g_{i,m-a}\|_2>2^{-4t}.
\end{equation}
Let us first finish the argument. If all the final differences
are large, none was ever zero. By \eqref{drop} and \eqref{ends}
each index can fail \eqref{near} at most $O(q^2t)\le a/4$
times in the intervening $a$ steps. At least half the steps
therefore satisfy \eqref{near} on at least half the indices.
Their total probability is at most
\[
                  2^a(2^j q^{-j/2})^{a/2}.
\]
Choose $q$ large enough to make this at most $2^{-11Dmj}$.
Then choose $\eta$ as above and $c$ small enough that
$2^{-\Omega(t^2)}\le2^{-11Dmj}$. This proves the claim
about coefficient arrays.

\topic{The two estimates in \eqref{ends}}
Write $U=G_i$, $h=|U|=2Q$. For independent uniform
$u_1,\ldots,u_\ell\in U$, a fixed $E\subset U$ and
$1\le t\le\log H$, we have
\[
 \Prob\left\{\max_z\#\{x\in Q_\ell:\textstyle\sum x_bu_b\in z+E\}
                    \ge H\right\}
       \le h\left(\frac{2^{\ell+1}|E|}{hH}\right)^t.
\]
Indeed $H$ points give at least $(H/2)^t$ ordered tuples
independent over $\F$. The corresponding sums are
independent uniform elements of $U$, since an odd minor
is invertible at every modulus. Count the tuples for each
translate and sum over the $h$ translates.

If $h\le2^t$ the first bound in \eqref{ends} is immediate.
Otherwise take $\ell=\log h-t\le m-2a$, $E=\{0\}$ and $H=2^t$.
The failure probability is at most $h2^{(1-2t)t}$.
On the complementary event the normalized count at each
residue is at most $2^{2t}$ and cannot increase in maximum.

Now fix the first $m-a$ columns. If the first bound holds
and $\|g_{i,m-a}\|_2\le2^{-4t}$, the set
$E=\{|g_{i,m-a}|>1/(2m^2)\}$ has density at most
$4m^4 2^{-8t}$. For the final maximum norm to exceed
$m^{-2}$, at least $2^{a-3t}$ binary sums of the last $a$
columns must belong to a translate of $-E$, by the first
bound. Since $4t\le a$, the same count gives probability
at most $h(8m^4 2^{-5t})^t$. Summing over $i$ proves
\eqref{ends}.
\end{proof}

\subsection{A single equation}\label{singlecover}
For a hyperplane we can replace the condition on the odd
coefficients by one on the support. We will use this to
describe a linear form by the positions of its variables.

\begin{corollary}\label{onecover}
For $j=1$ the conclusion of Proposition~\ref{cover} holds,
on increasing $C$, if we replace the absence of a short
relation by the requirement that the defining equation have
more than $C$ nonzero coefficients.
\end{corollary}
\begin{proof}
Take primitive integer coefficients and fix $\eta=2^{-D-3}$.
First reduce modulo $2^h$, for a sufficiently large fixed $h$.
If at most $\sqrt r$ coefficients survive, there are only
$2^{o(r)}$ reductions. We show that each zero set has density
at most $\eta$ if the support is sufficiently large.

Otherwise at most $\log(1/\eta)$ different orders occur among
the surviving coefficients. Indeed one of each order has
distinct subset sums. Fix $a$ with $2^{-a}\le\eta/2$.
There are only $O_\eta(1)$ terms of any given order $q>2^a$.
Indeed, $\ell$ terms of that order
generate the same cyclic subgroup, so by \eqref{cyclic}
the largest atom is at most $1/q+1/\sqrt \ell$.
Thus modulo $2^{h-a}$ there are
only $O_\eta(1)$ nonzero coefficients, including an odd one.
The projection of $V\cap Q_m$ onto these positions spans
the entire coordinate space, since the defining equation
uses more positions. A full minor there has bounded nonzero
determinant divisible by $2^{h-a}$, impossible for large $h$.
This proves the assertion in the sparse case.

If more than $\sqrt r$ terms survive, use the proof of
Proposition~\ref{cover} with $D'=D+h+1$. At its initial
modulus $q>2^h$, at least $\sqrt r/\log q$ terms have
the same order, greater than $q/2^h$. By \eqref{cyclic}
we have $\max_z K(z)\le2^h+o(1)$. Use $2^{h+1}$
in place of two in the choice of $Q$. The bound $3/Q$
in the sum increases to $(2^{h+1}+1)/Q$. The choice of $D'$
allows for this factor.
\end{proof}

\section{The remaining sections}\label{rest}
The estimate \eqref{twoways} requires enough columns and rows
to complete in both orders. For bounded $k$ we use a different estimate.

\subsection{An extra point}\label{singleapp}
Suppose that $B$ has rank $r$ and more than $r$ distinct nonzero columns.
Then the span of any $r$ basis columns contains a further binary point.
For random columns this is unlikely.

\begin{lemma}\label{extra}
There is an absolute constant $\sigma>0$ such that for all sufficiently
large $n$ and $1\le r<n$ a random $n\times r$ binary matrix $A$ satisfies
\[
 \Prob[\rank(A)<r\ \text{or}\ V_A\cap Q_n\ne\{0,A_1,\ldots,A_r\}]
   \le 2^{-\sigma n}.
\]
\end{lemma}

We prove this in Section~\ref{extra-sec}. For the corresponding problem for
sign matrices, Xie obtained a bound smaller than any fixed negative power
of $n$ in~\cite[Theorem~3 and Remark~4]{Xie}.

\subsection{\texorpdfstring{When $k\le r/\log r$}{When k is at most r/log r}}

We prove the second part of Proposition~\ref{split}.
Henceforth $h_R,h_C< 2^{r-\Lambda}$. By~\eqref{twoways} we are done if
$h_R,h_C<2^{r/32}$ and $k\ge k_0$ for some absolute constant $k_0$.
Take $K=2^{\varepsilon_0r}$ with $\varepsilon_0=\min(1/32,\sigma/(2k_0))$,
where $\sigma$ is the constant in Lemma~\ref{extra}.

Suppose first that $h_R,h_C<K$. Then we may assume that $k<k_0$. Fix the
positions of $r$ basis columns of $B$, and let $A$ consist of these columns.
Since $E_r$ does not occur, some column of $B$ is different from zero and
from the columns of $A$. By Lemma~\ref{extra} this happens for a proportion
of at most $2^{-\sigma n}$ of the matrices $A$. Each of the other $k$
columns has fewer than $K$ choices. Thus in our units the count is at most
\[
        \binom nk 2^{-\sigma n}K^k
                   \le 2^{-\sigma n/2+O(\log n)}.
\]

Otherwise we may assume that $h_C\ge K$. Fix a nonsingular $r\times r$
minor with least exponent of two, and project the column space onto these
row positions and any one more. As this projection is injective on the
column space, the image has at least $K$ binary points. Each new row is a
linear combination of the chosen $r$ rows. Suppose one of the resulting
equations has more than $C$ nonzero coefficients, with $C$ from
Corollary~\ref{onecover} for $\varepsilon=\varepsilon_0$.
For fixed positions of the basis columns and the projection,
and $H\le h_C<2H$, Lemma~\ref{retained} and \eqref{covercost}
bound the count divided by $2^{nr}$ by
\[
         C_1^r\,2^{-Dr}(C_1 r^2/H)^{k-1}(2H)^k
                    \le 2^{-Dr+O(n+k\log r)} .
\]
The implied constant is independent of $D$. Sum over dyadic $H\le2^r$
and at most $2^{O(n)}$ choices of positions, and take $D$ large.

It remains to consider the case in which all $k$ equations have bounded support.
Each takes $O_D(\log r)$ bits to specify. Indeed on its support
among the $r$ inputs we can choose independent binary inputs
and give their binary outputs. They exist since the chosen
rows are independent. Thus the space takes $O_D(n+k\log r)$
bits to specify. Its $n$ columns have at most $2^{n(r-\Lambda)}$
choices, which suffices.

\subsection{\texorpdfstring{When $k>r/\log r$}{When k exceeds r/log r}}
Now at least one section, say the column section, has size at
least $K$, by \eqref{twoways}. Take $j=\lceil\log r\rceil$.
Start with $r$ independent rows as above, and bring in $j$ more.
If there is a short relation as in Proposition~\ref{cover},
remove a row with an odd coefficient and bring in the next row.
By substitution all omitted rows remain combinations of the
current rows with odd denominators. Stop when we have $r+j$ rows
with no short relation or only $r+j-1$ rows left. Rows which occur
in sparse relations are removed in a similar way
in~\cite[Lemma~4.4]{LSYY}; see also~\cite[Lemma~2.1]{LYYd}.

\topic{If the rows run out}
Record the initial positions and at each step the positions of
the odd coefficients in the current list and the deleted position.
Use the other rows in their original order. This takes
$O_D(n+kj\log r)$ bits. In reverse order addition modulo two
restores every deleted row. Of the remaining $r+j-1$ rows
choose $r$ as a basis. The others have at most $h_R^{j-1}$
choices. For $h_R>2^u$, \eqref{rough} thus bounds the count
divided by $2^{nr}$ by
\[
                    2^{O_D(n+kj\log r)-(k-j+1)u}.
\]
Take $u=C_D(\log r)^2$ with a sufficiently large constant, since
$n=O(k\log r)$. For $h_R\le2^u$ interchange rows and columns
in \eqref{twoways} and use $p_0=2^{-\Lambda}$. The bound is
$2^{O(n+k\log r)+(k-s)(u-\Lambda s/k)}$. Both counts are
$2^{-\Omega(n)}$ in our units.

\topic{If $r+j$ rows remain}
We use the following estimate for adding a row, proved in
Section~\ref{last}. Let $A$ have $r$ independent binary columns
and $d<h(A)<L$. Adjoin a uniform binary row to form $A'$.
For $s\ge C_*d$ we have
\begin{equation}\label{grow}
       \E\left(\frac{h(A')}{d}\right)^s
        \le \left(\frac{h(A)}d\right)^{s-1}
                \exp(Cd/s-c/d).
\end{equation}
For each fixed choice of the $r$ basis columns and $r+j$
retained rows, put these rows first and complete them in a
prescribed order to $m_0=\min(n,r+\lceil C_*d\rceil)$ rows.
Write $A_m$ for the first $m$ rows of the basis columns and
$H_m=h(A_m)$. We count only cases in which the first $r+j$
rows have rank $r$, admit no short relation and have at least
$K$ points in their column section. Every other row up to $m_0$
is to have odd denominators on them. Call these conditions $E$.
They are necessary since projection preserves all the original
points. The event $E$ involves only $A_{m_0}$. We have
$H_{m_0}<L$ on $E$, since a full section on the first $r+j$
rows would give a zero row or two equal rows, hence a short
relation.

Apply Proposition~\ref{cover} with $\varepsilon=\varepsilon_0$ and
Lemma~\ref{retained} on these $m_0$ rows.
For $H\le H_{m_0}<2H$ we obtain
\begin{align*}
 \E\left[\ind_{\{E,\, H\le H_{m_0}<2H\}}
            (H_{m_0}/d)^{m_0-r}\right]
  &\le C_1^r 2^{-Drj}(C_1r^2/H)^{m_0-r-j}(2H/d)^{m_0-r}\\
  &\le 2^{-(D-1)rj+O_{C_*}(r\log r)} .
\end{align*}
Here the remaining factor $H^j$ is at most $2^{rj}$.
For each further row use \eqref{grow} with $s=m+1-r$.
The next row is uniform given $A_m$. We may restrict the
expectation to $H_m\ge K>d$ at each step, since $H_m$
cannot increase. Summing the dyadic estimates and iterating,
we find
\[
 \E\left[\ind_{\{E,\,H_n\ge K\}}(H_n/d)^k\right]
 \le 2^{-(D-1)rj+O_{C_*}(r\log r)}
     \exp\big(O(d\log(en/d))-c(n-m_0)/d\big).
\]
For each basis there are $H_n^k$ completions and $S(N,d)\ge d^k$
by putting the first $d$ elements in different parts. The positions
cost at most $\binom nr\binom n{r+j}\le2^{O(r\log(en/r))}$.
Choose $D$ sufficiently large after $C_*$ is fixed. For $n\le r^3$
the positive terms cost $O_{C_*}(r\log r)$ in the exponent,
and for $n>r^3$ we have $r\log n=o(n/r)$. The resulting bound is
\[
                  2^{-\Omega(r\log r+n/r)} .
\]
All the other cases cost at most $2^{-\Omega(n)}$. This proves
the second bound in Proposition~\ref{split}.

\section{Adding a row}\label{last}

We finish the proof of \eqref{grow}. Normalize as in
Section~\ref{red}, adjoining a positive first row and column.
We have $d$ independent sign columns. Write $H$ for the number
of linear forms, up to sign, which take sign values on all rows.
This is $h(A)$. A new binary row corresponds to a uniform sign
row $x$ with first entry one. Write $H(x)$ for the number of
forms which remain after adding it.

\begin{lemma}\label{row}
For $d$ sufficiently large, $d<H<L$ and $0\le\eps\le1$,
\begin{equation}\label{goodrow}
       \Prob[H(x)\ge(1-\eps)H]\le (d/H)\exp(Cd\eps-c/d).
\end{equation}
\end{lemma}

Indeed, take $\eps=1-y$ and integrate against $sy^{s-1}$
for $0<y<1$. Since $e^{1-y}\le y^{-1}$, the extra factor is
at most $s/(s-Cd)\le e^{2Cd/s}$ for $s\ge2Cd$, proving
\eqref{grow}.

For $\eps=0$ the bound without $e^{-c/d}$ follows from
\eqref{walsh}. For positive $\eps$ the failed entries can be
arbitrarily large. We first show how to apply the same comparison
when some entries fail. Lower bounds for the rank of a Hadamard matrix
after a change of some of its entries are studied under the name of
matrix rigidity; see Lokam~\cite{Lok}, Kashin and Razborov~\cite{KR} and
de Wolf~\cite{dW}. For the strict bound we need just one translation of
the column labels.

\subsection{Comparing with the Walsh matrix}

Let $X$ be the set of rows $x$ in \eqref{goodrow}, $x_1=1$.
It contains all the original rows. Use as columns the $H$ forms
$f$, oriented to be positive on the all-ones row. These include
the coordinate forms. In the table $M_{xf}=f(x)$ each row
has at most $\eps H$ failures, where a failure is an entry
different from $\pm1$.

Select some rows, including a fixed basis of original rows
containing the all-ones row. Keep only forms taking signs
there and rows expressible in terms of the selected ones with
odd denominators. The coefficients in each such expression sum
to one, by the first coordinate. Hence $(1-f(x))/2$ has odd
denominator. Its table has rank at most $d-1$ as it vanishes
on the all-ones row and its columns are linear in $x$.
Reduce modulo two and change bits $z$ to $(-1)^z$ to obtain a
table $D$. It agrees with $M$ at every sign entry. The rows
are distinguished by the coordinate forms and the columns by
the original basis. Thus, as in \eqref{walsh},
\[
        D_{ab}=(-1)^{a\cdot b},\qquad
        a,b\in\F^{d-1},\qquad \|D\|_{\op}^2\le L ,
\]
with distinct labels on both sides, each including zero.

\topic{Few failures}
For $\eps\le1/(100d)$ add a basis of $X$ with least exponent
of two in its determinant. This keeps all rows and loses at
most $d\eps H$ columns. Let $P$ be the orthogonal projection
onto the linear functions on $X$. For each form $f$ let $t_f$
be the sum of $P_{xx}$ over the failures in its column.
Since $\sum t_f\le d\eps H$, discarding those with $t_f>1/2$
loses at most $2d\eps H$ further columns.
For a remaining column $v=(f(x))_{x\in X}$ we have
$|v_x|^2\le P_{xx}\|v\|^2$, so
$\|v\|^2\le |X|+t_f\|v\|^2\le |X|+\|v\|^2/2$.
As $P_{xx}\ge1/|X|$ by the constant function,
\[
                   \|M-D\|_{\rm F}^2\le6d\eps |X|H .
\]
For every subtable, projected onto the column space of the
corresponding $M_0$, we have
\begin{equation}\label{sub}
 \|D_0\|_{\rm F}^2
        \le L\rank(M_0)+\|M_0-D_0\|_{\rm F}^2 .
\end{equation}
For the full table this gives $(1-9d\eps)|X|H\le dL$.

\topic{More failures}
Suppose $1/(100d)\le\eps\le1/32$. Add $\ell=8d$ independent
uniform rows of $X$ to the fixed original basis. Write
$G=\sum_i x_i^\tr x_i$ for all $9d$ selected rows.
Keep only rows with odd denominators as above and
$xG^{-1}x^\tr\le1$. At least $H/2$ forms fail on at most
$2\eps |X|$ rows. Each passes the sample with probability
at least $(1-2\eps)^\ell$. Given that it does, the $\ell$ draws
are independent and uniform on its good rows.

One more draw from those rows is kept with probability at least
$1-3d/(\ell+1)$. Indeed, among $\ell+1$ draws at most $d$ fail
the denominator condition against the others, by taking
a basis of least exponent at two in the enlarged list.
If $G_+$ includes the last draw, at most $2d$ of the rows satisfy
$xG_+^{-1}x^\tr>1/2$, by taking the trace. For each of the others
$2x^\tr x\le G_+$, which gives the desired inequality on
deleting that row. Now use exchangeability.

Thus conditional on the form passing, the expected number
of kept rows exceeds $|X|/2$. With probability at least $1/4$
we keep at least $|X|/4$. Summing over the forms gives a list
with $u\ge |X|/4$ rows and $v\ge H(1-2\eps)^\ell/8$ of these
forms. At most $8\eps$ of the entries fail. Write
\[
       f(x)=(xG^{-1/2})(G^{1/2}f),\qquad
       \|xG^{-1/2}\|\le1,\qquad\|G^{1/2}f\|=3\sqrt d .
\]
Thus the factorization norm of $M$, see~\cite{LMSS}, is at most
$3\sqrt d$. Taking tensor powers gives
$|\langle D,M^{\circ i}\rangle_{\rm F}|\le
\sqrt{Luv}(3\sqrt d)^i$ for entrywise powers, by the operator
norm bound. Put $z=32\eps\le1$. At a good entry the product
$D_{xf}\sin(zM_{xf})$ equals $\sin z$. Expanding the sine
entrywise we get
\[
     zuv/4\le\langle D,\sin(z M)\rangle_{\rm F}
       \le\sqrt{Luv}\,(e^{3z\sqrt d}-1)
       \le3z\sqrt{dLuv}\,e^{3z\sqrt d}.
\]
This proves \eqref{goodrow} on increasing $C$ since $d\eps\ge1/100$.
For $\eps>1/32$ use $H\le L$.

\subsection{A translation of the column labels}

It remains to prove the strict factor in the case of few failures.
If no constants worked, the bound already proved would give a
sequence with $d\to\infty$, $d^2\eps\to0$ and
$|X|H/L\ge d-o(1)$. Indeed take $C$ tending to infinity and
$c$ tending to zero in a sequence of violations.
Discard also the columns failing on more than $\sqrt\eps$
of the rows. In all we lose $o(H/d)$ columns. Transpose if
necessary so that the row and column label sets $A,B$ have
sizes $u\ge v$. Then
\begin{equation}\label{nearfull}
 \theta=uv/L=d+o(1),\qquad \|D-M\|_{\rm F}^2/L=o(1),
\end{equation}
and each row and column fails on a fraction $o(1/d)$ of the
opposite set. Both sets of labels span $\F^{d-1}$. Otherwise
the operator norm squared is at most $L/2$ by the same factorization
using distinct labels, contradicting \eqref{sub}.
In either orientation we have $d$ independent rows with no failures,
from the original basis or the coordinate forms.

We have $u/L\le3/4$. This holds for the forms, since $H<L$
and the original rows contain more than $d$ types. If $|X|>3L/4$,
then $H=O(d)$, so $\eps H<1$ and no entry fails. As $H>d$,
a form other than a signed coordinate again gives $|X|\le3L/4$.

For $g\in\F^{d-1}$ set
\[
 \mu(g)=\frac1{Lu}\left|\sum_{a\in A}(-1)^{a\cdot g}\right|^2,
 \qquad T=D^\tr D/L.
\]
By orthogonality $\sum_g\mu(g)=1$. The eigenvalues of $T$
are at most one. Their sum is $\theta$ and the largest $d$
sum to at least $\theta-o(1)$, by projecting onto the columns
of $M$ as in \eqref{sub}. Expanding the squares gives
\[
 \theta\sum_g\mu(g)\frac{|B\setminus(B+g)|}{v}
              =\operatorname{tr}(T-T^2)=o(1).
\]
Since $\mu(0)=u/L\le3/4$, some $g\ne0$ loses only $o(v/d)$
columns. Pair $b$ with $b+g$ whenever both belong to $B$.

On the $d$ independent rows without failures, translation of
a column multiplies its coordinates by fixed signs. For any
other row omit also the pairs on which this row fails.
The remaining columns still have rank $d$ in $M$, by \eqref{sub}
and \eqref{nearfull}, since we lost only $o(v/d)$ columns.
Consequently the row as a linear functional on the $d$ basis
entries is an eigenvector of this diagonal map, with eigenvalue
$(-1)^{a\cdot g}$. Both signs occur since $A$ contains zero
and spans.

Let $i\le d/2$ be the smaller eigenspace dimension. At most
$2^{i-1}$ rows belong to it. Indeed the rows take signs on
$d$ independent columns without failures, and are distinct up
to sign on those columns. The other rows have rank at most
$d-i$. Apply \eqref{sub} to them to obtain
\[
             i-o(1)\le 2^{i-1}\frac vL
                         \le 2^{i-1}\sqrt{(d+o(1))/L}.
\]
This is impossible uniformly in $1\le i\le d/2$, since
$2^i/i$ is nondecreasing. This proves Lemma~\ref{row}.

\subsection{Bounded ranks}
The same argument at zero error rules out equality in
\eqref{walsh} for $d\ge3$ when both sides have more than $d$
types. Indeed the complete sign table itself supplies the bases
without failures, $\mu(0)<1$ by the three quarters bound, and
$2^{i-1}\sqrt{d/2^{d-1}}<i$ for $1\le i\le\lfloor d/2\rfloor$.
For $d\ge4$ this also follows from the stability theorem of Kupavskii
and Tsarev~\cite[Theorem~3]{KT}.
For fixed $d$ only finitely many tables are possible, since
each side has at most $L$ types. Each gives at most $(4uv)^N$
matrices by choosing signs and types of rows and columns.
As $S(N,d)\ge d^N/(2d!)$ for large $N$, strict inequality
gives an exponentially small count in our units.

\section{An extra point in the span}\label{extra-sec}

We prove Lemma~\ref{extra}. By adjoining independent columns we may
assume that $r=n-1$. Indeed, if the enlarged matrix has full column rank,
an extra point of the original span is still an extra point.

For a basis $A$ and an integer point $y\in V_A$, write $hy=Ab$ with
$b\in\Z^{n-1}$ and $h=h_A(y)$ the least positive integer possible.
Such an integer exists by Cramer's rule. The congruence $Ab=0\bmod h$
will give a bound on $h$. To bound $|b_i|$ when $b_i\ne0$, we exchange
$A_i$ and $y$. In the new basis the denominator of $A_i$ is $|b_i|$.
Xie uses the invariance under permutations of the columns for a similar
purpose in the proof of~\cite[Proposition~1]{Xie}.

\subsection{Counting linear relations}
Let $Y$ be an $N\times m$ random binary matrix with $|N-m|\le1$.
For $f$ with entries in $\Z/q\Z$ or $\R$, write $u=u(f)=\Prob_x[xf=0]$,
where $x$ is a uniform row in $Q_m$. We need the following two estimates.
For some absolute constants $c_0,c_1>0$, all sufficiently large $m$
and $1\le t\le c_0m$,
\begin{align}
 \Prob[\exists q,f:\ Yf=0,\ u\ge2^{-t},\ qu>9/8]
     &\le 2^{-c_1m},\label{cyc}\\
 \Prob[\exists f\in\R^m:\ Yf=0,\ 2^{-t}\le u\le3/8]
     &\le 2^{-(1+c_1)m}.\label{realtest}
\end{align}
In~\eqref{cyc}, $q$ ranges over all integers at least two and the
coordinates of $f$ generate $\Z/q\Z$. We shall apply~\eqref{cyc} to $A$
and~\eqref{realtest} to $(A,y)$. The factor $2^{-m}$ in the latter
estimate allows us to sum over $y$.

\topic{Choosing coordinates}
As in Section~\ref{inverse} we express all but a few of the coefficients
as differences of two subset sums of the others. Here we need each such
representation to occur with probability greater than $u$.
For $T\subseteq[m]$ let $\mu_T$ be the law of $\sum_{i\in T}x_i f_i$,
$R_T(v)=\sum_w\mu_T(w)\mu_T(w+v)$ and $\beta_T=R_T(0)$. For $i\notin T$,
\[
        \beta_{T\cup\{i\}}=(\beta_T+R_T(f_i))/2\le\beta_T.
\]
For each $f$ in~\eqref{cyc} or~\eqref{realtest} we will find
$T\subseteq S\subseteq[m]$, $|S|\le Ct$, such that
\begin{equation}\label{repr}
 R_T(f_i)\ge\lambda u\quad(i\notin S),\qquad
        \lambda=1.005\ \text{in \eqref{cyc}},\quad
        \lambda=9/4\ \text{in \eqref{realtest}}.
\end{equation}
Here $R_T(f_i)$ is the probability that two independent subset sums
on $T$ differ by $f_i$.

Fix $\delta=10^{-3}$. For a probability measure $\mu$ of finite support put
$R(v)=\sum_w\mu(w)\mu(w+v)$, $\beta=R(0)$ and
\[
 D(\mu)=\{v:\|\mu-\mu(\cdot+v)\|_2\le \delta\sqrt\beta\}.
\]
Write $D=D(\mu)$ and let $jD$ be the set of all sums of $j$ elements of
$D$. For $v\in16D$ the triangle inequality gives
$R(v)\ge(1-128\delta^2)\beta$. Summing over $16D$ we obtain
$|16D|\beta\le1.001$. Note that $0\in D$ and $D=-D$.

Take $\gamma=1.01$ in~\eqref{cyc} and $\gamma=5/2$ in~\eqref{realtest}.
Starting with $T$ empty, add an unused coordinate with
$f_i\notin D(\mu_T)$ as long as possible. Each step multiplies $\beta_T$
by at most $1-\delta^2/4$, and $\beta_T\ge\beta_{[m]}\ge u^2$, so this
takes $O(t)$ steps. If at the end $\beta_T\ge\gamma u$, we have
\eqref{repr}, with $S$ all the coordinates used so far. Otherwise set $T$
aside and repeat on the remaining coordinates.

Suppose we obtain a sufficiently large constant number of disjoint
sets $T_1,\ldots,T_\ell$ with $\beta_{T_i}<\gamma u$. Put
$I_j=\bigcup_{i\le j}T_i$. For $1\le j<\ell$, Cauchy--Schwarz gives
\[
 u^2\le\beta_{I_j}\beta_{[m]\setminus I_j}\le\beta_{I_j}\beta_{T_\ell},
                   \qquad u/\gamma\le\beta_{I_j}\le\gamma u .
\]
Thus for some $j\le\ell-2$ we have, with $I=I_j$ and $J=T_{j+1}$,
$\sum_vR_J(v)R_I(v)=\beta_{I\cup J}\ge(1-\delta^3)\beta_I$.
Outside $D=D(\mu_I)$ we have $R_I<(1-\delta^2/2)\beta_I$. Since
$R_J(v)\le\beta_J\le\gamma^2\beta_I$, it follows that
\[
 \sum_{v\in D}R_J(v)\ge1-2\delta,\qquad
              |D|\beta_I\ge(1-2\delta)/\gamma^2 .
\]
In \eqref{realtest}, $R_J(0)=\beta_J<15/16$, so $|D|\ge2$. On the real line
$|16D|\ge16(|D|-1)+1$ by ordering the summands. Hence
$|16D|\beta_I\ge(17/2)|D|\beta_I>1.001$, a contradiction.

In \eqref{cyc}, $|D|\beta_I>0.97$ implies $|4D|<2|D|$. Since $D$ and $v+D$
are both contained in $4D$, they meet for every $v\in3D$. Thus
$3D\subseteq 2D$, and $2D$ is a subgroup. For $v\in D$, convolution and
Cauchy--Schwarz give
\[
 |\mu_{[m]}(v)-u|\le \delta\sqrt{\beta_I\beta_{[m]\setminus I}}
                  \le \delta\gamma u .
\]
Hence $\mu_{[m]}(D)\ge (1-\delta\gamma)u|D|>1/2$. Flipping a given bit is a
permutation of the cube, so for some choice of bits the sums before and
after the flip both lie in $D$. Hence every $f_i\in2D$. They generate the
group, whence $qu\le\gamma q\beta_I\le1.001\gamma<9/8$, a contradiction.
This proves \eqref{repr} in both cases.

\topic{Counting the matrices}
For each $Y$ in either event choose one witness $f$, with the least
possible modulus in~\eqref{cyc}. Enlarge $S$ to size
$s=\lceil Ct\rceil\le\min(m,N)$, decreasing $c_0$ if necessary.
Fix $S,T$. Form an $m\times s$ integer matrix $P$ with columns indexed by
$S$, the identity on $S$ and, on each other row, the difference of two
independent uniform binary rows on $T$, extended by zero. Make the choices
independently. By \eqref{repr},
\[
              \Prob_P[f=P f_S]\,u^{-(m-s)}\ge\lambda^{m-s}.
\]

Conversely, fix $P$. We shall bound the expected weight of the matrices
whose chosen witness has the form $f=Pz$, $z=f_S$, where each such
matrix has weight $u^{-(m-s)}$. Specify the positions and values $X$ of
$s$ rows of $Y$ and put $G=XP$. We group the matrices so that within
each group every witness gives an equation satisfied by every matrix.

In~\eqref{realtest} choose the $s$ rows to contain a row basis of $YP$.
Then $Gz=0$ implies $YPz=0$ throughout the group.
For prime $q$ in~\eqref{cyc}, start with a row basis modulo $q$,
extend it to a real row basis and fill the list to size $s$. Fix a
nonzero minor $\Delta$ of $G$ of order $\rank(G)$, taking $\Delta=1$
at rank zero. If $q\mid\Delta$, specify $q$ as well. There are
$O(m\log m)$ choices since $|\Delta|\le s!m^s$. For all other primes
one group suffices. Indeed, for any such prime and every matrix in
this group,
\[
 \rank_{\mathbb F_q}(G)=\rank(G)=\rank(YP)\ge\rank_{\mathbb F_q}(YP).
\]
Thus $G$ and $YP$ have the same row space modulo $q$.

If $q=q_0p$ is composite with $p$ prime, specify $q_0,p$ and
$z_0=z\bmod q_0$. For each proper divisor $q'>1$ of $q$ the reduction of
$f$ still generates $\Z/q'\Z$, and the probability $u'$ of the equation
modulo $q'$ is at least $u$. Since $q$ is minimal, $q'u'\le9/8$.
Hence $q_0,p\le(9/8)2^t$. Choose the $s$ rows to span the row space
of $YP$ modulo $p$. Two possible lifts of $z_0$ differ by $q_0g$
with $Gg=0\bmod p$, whence $YPg=0\bmod p$ throughout the group.
Consequently both lifts give the same equation on the rows of $Y$
modulo $q$.
For fixed positions and $q_0,p$, each possible $z_0$ gives a test
$xPz_0=0\bmod q_0$ of probability at most $9/(8q_0)$. All $s$ rows
of $X$ must pass it. Thus the expected number of such $z_0$ is at
most $q_0^s(9/(8q_0))^s\le2^s$.

Fix $P$, the row positions and $X$. In each nonempty group choose a
witness for which $u$ is least, say $u_*$. This choice can be made
before exposing the remaining rows, by considering all possible
completions of $X$. For membership in this group all $N-s$ remaining rows
must satisfy this one equation. The expected weight from the group is
therefore at most $u_*^{N-s}u_*^{-(m-s)}\le2^t$.
Averaging over $X,P$ and summing over the choices above we bound the
probability by
\[
 \binom ms2^s\binom Ns
 \frac{2^t(1+O(m\log m)+2^{2t+4+s})}{\lambda^{m-s}} .
\]
The logarithms of the binomial coefficients are $O(s\log(em/s))$.
Since $\lambda>1$ in \eqref{cyc} and $\lambda>2$ in \eqref{realtest},
taking $c_0$ small enough proves both claims.

\subsection{Exchanging one column}
Let $m=n-1$ and $a=\lfloor c_2 n\rfloor$, where $c_2>0$ is small
enough that we may take $t=16a$ above. If $h_A(y)\ge2^{12a}$, then
$Ab=0$ modulo every divisor of $h_A(y)$. Minimality of $h_A(y)$
implies $\gcd(h_A(y),b_1,\ldots,b_m)=1$. Thus the coordinates of $b$
generate the group for each such modulus. Either $h_A(y)$ has a prime
factor at least $2^{3a}$, or multiplying its prime factors one at a
time gives a divisor in $[2^{12a},2^{15a})$. We exclude both cases.

\smallskip\noindent\emph{Primes $p\ge 2^{3a}$.}
Following Xie in~\cite[proof of Lemma~10]{Xie}, we first restrict the
possible primes and then use an independent row. If $A$ has rank
less than $m$ modulo $p$, some row can be omitted without changing
the row space modulo $p$. Fix the position of this row and let $Y$
consist of the other $m$ rows.

First we show that $\Prob[\det(Y)=0]\le2^{-\Omega(n)}$.
Fix a prime $p\ge2^{3a}$. If $Y$ is singular over $\R$, it is
singular modulo $p$, so some row can be omitted without changing
its row space modulo $p$. For each choice of this row apply~\eqref{cyc}
to the other $m-1$ rows with $t=a$. Except with probability $2^{-c_1m}$,
every nonzero vector in their kernel modulo $p$ has $u<2^{-a}$.
Fix one such vector. The omitted row annihilates it with probability
at most $2^{-a}$. Sum over the $m$ choices.

If $\det(Y)\ne0$, every possible $p$ divides $\det(Y)$, leaving
$O(m\log m)$ choices. Apply~\eqref{cyc} to $Y$ for all primes at
once and use one kernel vector per prime on the first omitted row.
Summing over its position also excludes $\rank(A)<m$ except with
probability $2^{-\Omega(n)}$.

\smallskip\noindent\emph{Integers $2^{12a}\le q<2^{15a}$.}
By \eqref{cyc} it suffices to consider $qu\le9/8$. For uniform
$f\in(\Z/q\Z)^m$, the sums on two distinct nonzero binary rows are
independent and uniform, since some minor of order two is $\pm1$.
Adding the variances and accounting for the zero row gives
$\E_f(qu-1)^2\le q^2 2^{-m}$. For $qu\le1+1/(2n)$ we have
$(qu)^n\le2$. On the rest of the range it is at most
$4n^2(9/8)^n(qu-1)^2$. Thus for small $c_2$,
\[
 \sum_{f:\,qu\le9/8} u^n
       =q^{-1}\E_f[(qu)^n\ind_{\{qu\le9/8\}}]\le 3/q.
\]
A generating solution has $\varphi(q)$ distinct unit multiples.
Summing $3/(q\varphi(q))$ suffices since $\varphi(q)\ge\sqrt{q/2}$
by the prime power formula.

Call a basis $A$ exceptional if $h_A(y)\ge2^{12a}$ for some integer
point $y\in V_A$. The preceding estimates give
$\Prob[A\text{ is exceptional}]\le2^{-\Omega(n)}$.

We must also exclude exceptional bases obtained by an exchange.
As in~\cite[(25)]{Xie}, give each pair $(A,y)$ with $y$ an extra point
weight $1/(H(V_A)-m-1)$. Each basis with an extra point contributes
one. If the $m+1$ columns contain an exceptional basis $A'$, choose
one by a fixed rule. For fixed $A'$ and a fixed position of exchange,
each of the $H(V_{A'})-m-1$ possible omitted points recovers at most
one pair. Since $V_{A'}=V_A$, their weights sum to at most one.
There are $m+1$ choices, including no exchange, so these pairs still
contribute at most $2^{-\Omega(n)}$ after averaging over $A$.

For a remaining pair write $hy=Ab$, $h=h_A(y)$. If $b_i\ne0$,
replacing $A_i$ by $y$ gives a basis $A'$ with $h_{A'}(A_i)=|b_i|$.
Indeed $|b_i|$ works by rearrangement. If $gA_i$ is an integer
combination of $A'$ with coefficient $w$ on $y$, then $wy\in A\Z^m$,
so $h\mid w$ and $g=wb_i/h$. Thus $h$ and all $|b_i|$ are below $2^{12a}$.

Finally, take $y$ to be an independent random binary column.
At least two $b_i$ are nonzero, since $y$ is an extra point.
Fix all but three bits with nonzero coefficients in one row of
$hy=Ab$. Complementing bits if necessary makes the three coefficients
positive, so the solutions form an antichain. Hence $u\le3/8$.
For $u<2^{-16a}$ we sum over at most $2^{(12a+2)n}$ coefficient
lists, each of probability at most $2^{-16an}$. Otherwise we
apply~\eqref{realtest} with $t=16a$ to $(A,y)$. Multiplying by $2^n$
to sum over $y$ still gives $2^{-\Omega(n)}$. This proves
Lemma~\ref{extra} and completes the proof of Theorem~\ref{main}.

\section*{Use of generative AI}
In November 2026 the authors proved the rate~\eqref{rate}, uniformly in
$k$, by a change of basis in which all the new vectors satisfy the same
random parity equations. A version of this argument is
Lemma~\ref{retained}. In looking for more precise estimates the authors
then used ChatGPT and Codex (OpenAI), which suggested the main ideas leading
from the rate to Theorem~\ref{main}. These tools were also used in working out
and checking parts of the proofs. The authors take full responsibility for the contents of the
paper.

\bibliographystyle{amsplain}
\bibliography{ref}
\end{document}